\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1.12in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Information in Conditional Copies and Approximation of Overlapping Entropy Profiles},
pdfauthor={Junho Yeo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\calE}{\mathcal E}
\newcommand{\calL}{\mathcal L}
\newcommand{\calM}{\mathcal M}
\newcommand{\calP}{\mathcal P}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\mathop{\rm Var}}
\newcommand{\tr}{\mathop{\rm tr}}
\newcommand{\rank}{\mathop{\rm rank}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sh}{d_{\mathrm{Sh}}}
\newcommand{\lin}{d_{\mathrm{lin}}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\pr}{\Pr}
\newcommand{\bits}{\mathrm{bits}}
\begin{document}
\title[Conditional copies and overlapping entropy profiles]{Information in Conditional Copies and\\ Approximation of Overlapping Entropy Profiles}
\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{Preprint v1.0, December 24, 2026}
\begin{abstract}
How much information do two conditionally independent draws from a random
law share? If each draw carries $x$ nats about the law, we bound their
mutual information from below in terms of $x$ and the rank of the channel.
The bound allows conditioning and uses only the average rank. We characterize
equality by weighted designs and prove that the quadratic coefficient at
zero is optimal at every fixed rank. Applied to the five-variable inequality
of Makarychev, Makarychev, Romashchenko and Vereshchagin, the bound
quantifies a restriction on near equality.

We also fit all 23 entries of two overlapping entropy tables by one
scaled five-variable profile. For $r=(5-3\log_2 3)/2$ and parameter
$0<w\le 1/2$, almost-entropic profiles beat the linear error $r/10$.
The optimal error is $(r-w)/10$ on $[0,r/6]$. At $w=r$ it lies in
$[r/22,0.006907051462)$ bits. Approaching this lower bound would require
all five alphabets to grow, even with a free common scale.
\end{abstract}
\maketitle

\section{The approximation problem}

Two probability laws on overlapping sets of variables can be joined whenever
they induce the same law on the overlap. One simply samples the two remaining
parts independently given the common variables. If only the entropies of
subsets are recorded, the analogue can fail even when each table separately
comes from a finite law. How much must we change the entries to obtain a
joint profile? We answer this question on part of a one-parameter family and
compare three approximation problems on the entire family.

The obstruction to a good fit comes from a conditional copy. To quantify
it we first ask a question about arbitrary finite channels, independent of
the tables. Given $A,B$, draw $Z,Z'$ independently from the same channel.
Write $x=I(Z;B\mid A)$ and $y=I(Z;Z'\mid A)$ in nats, and let $k$ be
the mean over $A$ of the real rank of the conditional joint matrix of
$(B,Z)$ minus one. We prove
\[
 ky\ge e^x(x-1)+1\ge \cosh x-1\ge x^2/2 .
\]
The lower bound $e^x(x-1)+1$ is pointwise best possible without fixing $k$.
Section~\ref{sec:rank} gives a stronger bound at finite rank, identifies
all equality cases and applies the result to the copy inequality of
Section~\ref{sec:copy}. Readers interested only in channels may begin
with Section~\ref{sec:rank}.

\subsection{Two tables}
We use bits unless explicitly stated otherwise. Juxtaposition denotes a
set of labels or its tuple of variables. We set $H(\varnothing)=0$ and
write $H(X\mid S)=H(SX)-H(S)$ and
$I(X;Y\mid S)=H(X\mid S)-H(X\mid SY)$, with the same conventions for
other set functions. Let $C,D$ be independent fair bits and put
\[
 A=C\wedge D,\qquad B=C\vee D,\qquad
 a=H(A)=H(B)=2-\tfrac34\log_2 3 .
\]
The entropy of $AB$ is $3/2$. Thus
\[
 r=I(A;B)=2a-\tfrac32=\tfrac12(5-3\log_2 3)
   =0.122556248918\ldots .
\]
For either fixed input one output is constant, so $I(A;B\mid C)$ and
$I(A;B\mid D)$ both vanish. This is the binary Ingleton counterexample
of Hammer, Romashchenko, Shen and Vereshchagin~\cite{HRSV}, up to complementing
one input and one output.

Write $V=ABCDE$ and
$\calM=(2^{ABCD}\cup 2^{ABCE})\setminus\{\varnothing\}$. Of the 31
nonempty subsets of $V$, we observe exactly the 23 that do not contain
both $D$ and $E$. Define $h_w$ on $ABCD$ by the law just given. On the
second table prescribe the increments, for $R\subseteq ABC$,
\begin{equation}\label{eq:target}
 h_w(RE)-h_w(R)=
 \begin{cases}
 r+w & R=\varnothing,\\
 w & R=A,B,AB,\\
 0 & C\in R .
 \end{cases}
 \qquad 0\le w\le\tfrac12 .
\end{equation}
In particular $I(A;E)=I(B;E)=I(AB;E)=r$. At $w=0$ the second
table asks for a function of each of $A$ and $B$ accounting for all
their mutual information. Increasing $w$ relaxes this demand while
keeping $E$ a function of $C$.

The second table is itself entropic. Give each group in the following
display a separate independent random bit of the indicated entropy
and let each variable observe all bits assigned to it.
\[
\begin{array}{c|ccccc}
\text{group}& A,\ B&AC,\ BC& ABCE & C & CE\\ \hline
\text{entropy per group}&1/2&1/4-r/2&r&1/2-w&w
\end{array}
\]
Here and below a shared bit contributes its entropy to each subset
meeting the group. Biased bits realize every indicated entropy.
Adding these contributions verifies both the restriction to $ABC$
and~\eqref{eq:target}.

\subsection{Three distances}
Let $\calE$ be the closure in $\mathbb R^{31}$ of all profiles $\lambda H$
for finite laws on $V$ and $\lambda>0$.
A single $\lambda$ multiplies all the entropies. Independent products add
profiles. Clearing denominators of rational weights and taking limits
therefore gives a closed convex cone. In particular, a convex combination of
profiles belongs to $\calE$ even though mixing the laws generally gives a
different entropy vector.

Let $\calL$ be the closed conic hull of the rank functions of five
subspaces over finite fields, allowing different fields in the same sum.
The rank of a set is the dimension of the sum of its subspaces. Evaluating
a uniform linear functional on bases of these subspaces realizes the rank
profile up to a common factor. Let $\calP$ be the cone of normalized,
monotone, submodular functions on $V$, with normalization $h(\varnothing)=0$.
We have $\calL\subseteq\calE\subseteq\calP$. Write
\[
 e_w(q)=\max_{S\in\calM}|q(S)-h_w(S)|,\quad
 d(w)=\min_{q\in\calE}e_w(q),\quad
 \lin(w)=\min_{q\in\calL}e_w(q),\quad
 \sh(w)=\min_{q\in\calP}e_w(q).
\]
Each minimum exists. A bound on the error bounds every singleton,
hence all ranks by subadditivity, and the cones are closed.
We call the elements of $\calE$ almost-entropic profiles.
The three distances are convex in $w$ by interpolation of fits and targets.
We impose no conditional equalities on the fit. Even the shared entries
on $ABC$ may move, with the same values used in both tables.

\begin{theorem}\label{thm:main}
For $0\le w\le1/2$ the two comparison distances are
\[
 \sh(w)=\frac{\max\{r-w,0\}}{10},\qquad \lin(w)=\frac r{10}.
\]
The function $d$ is nonincreasing, satisfies $d(w)\ge r/22$, and obeys
\[
 d(w)=\frac{r-w}{10}\quad(0\le w\le r/6),\qquad
 d(w)<\frac r{10}\quad(0<w\le1/2).
\]
With $w_1=181/1250$, we have the strict bounds
\[
 d(r)<0.006907051462,\qquad d(w_1)<0.006885108749 .
\]
The chord joining these two upper bounds is a strict upper bound on
$[r,w_1]$. The second bound holds up to $1/2$.
\end{theorem}

In particular, the Shannon inequalities allow exact agreement from $w=r$
onward, while every almost-entropic fit still incurs a positive error.
All strict upper bounds hold for some scaled finite law by density. The
following theorem concerns the size of such laws near the lower bound.

\begin{theorem}\label{thm:finite}
For a finite law write $m_X=|\operatorname{supp} X|$. If
$\varepsilon=e_r(\lambda H)\le r/10$ and $\lambda>0$, then
\begin{equation}\label{eq:finite}
 22\varepsilon-r\ \ge\
 \max\left\{\frac{2^{-22}}{\min(m_A-1,m_B-1,m_C,m_E-1)},
              (4096m_D)^{-1024}\right\}.
\end{equation}
Consequently every support size must tend to infinity along any sequence
of scaled finite laws whose errors at $r$ tend to $r/22$.
\end{theorem}

The constants in~\eqref{eq:finite} are small. The point is the uniformity
in the scale and in the other four alphabets. It remains open whether
$d(r)=r/22$.

\subsection{Relation to earlier work}
Mat\'u\v{s}~\cite{M} studied adhesive extensions, in which the two new
parts are conditionally independent over the intersection.
Csirmaz~\cite[Theorem~10]{C} characterized ordinary polymatroid amalgamation
for precisely the projection from 31 to 23 coordinates used here.
His Example~13 gives a pair of linearly representable restrictions admitting
a polymatroid amalgam but no adhesive extension. In our family any exact
polymatroid amalgam is automatically adhesive, since $h_w(E\mid ABC)=0$.
For $w\ge r$ the obstruction to an almost-entropic amalgam persists even
with this property.

The linear obstruction is Ingleton's inequality~\cite{I}.
Ercan~\cite[Theorem~5.1, p.~7]{Ercan} determines the distance from the
four-block V\'amos rank to normalized ranks of grouped matching circuits.
The maximum-norm case uses the same ten Ingleton coefficients and attains
error $1/10$. There is also a direct overlap in the upper bound:
Section~\ref{sec:matching} extends his construction to fit both tables
simultaneously. The fifth label and this extension are not part of his
theorem. Our focus is the comparison on all 23 coordinates, the strict
nonlinear improvement, and the restrictions on finite alphabets near the
five-variable lower bound.

Our other separating form is the $n=2$ inequality of Makarychev,
Makarychev, Romashchenko and Vereshchagin~\cite[Theorem~1]{MMRV}.
The copy proof in~\cite[Theorem~24]{D} makes it possible to track its
slack. For related families of homogeneous five-variable inequalities see
Csirmaz and Csirmaz~\cite[Theorems~1 and~2]{CCfive}. Our rank bounds
concern individual probability laws and are not homogeneous constraints
on the almost-entropic cone. The coding operations below are instances of principal extension,
contraction and grouping. See the convolution theorem of
Mat\'u\v{s}~\cite{MC07}, \cite[Section~2.4]{MC} and \cite[Theorem~9]{D}.
We give a direct argument to keep track of simultaneous approximations
at boundary rates. Our results concern the distances, their witnesses,
and quantitative restrictions on finite laws near equality.

\section{Exact distances and a finite nonlinear witness}\label{sec:simple}

If an observed linear form $L$ is nonnegative on a cone but has value
$-b<0$ at $h_w$, every fit in the cone incurs error at least
$b/\|L\|_1$, where the norm sums absolute coefficients after cancellation.

\subsection{Two separating forms}
Every $h\in\calP$ satisfies
\begin{align}
 &h(A)+h(B)+h(CD)+h(ABD)+h(E)\notag\\
 &\hspace{12mm}\le h(AD)+h(BD)+h(AE)+h(BE)+h(CE).
 \label{eq:sh}
\end{align}
In~\cite[Theorem~10]{C} choose the upper alternatives and put
$x=E$, $y=D$ with $a,b,c$ corresponding to $A,B,C$. For a direct proof, start from $h(DE)+h(ABDE)\le h(ADE)+h(BDE)$.
On the left use $h(D\mid E)\ge h(D\mid CE)\ge h(CD)-h(CE)$
and $h(ABDE)\ge h(ABD)$. On the right use $I(D;E\mid X)\ge0$
for $X=A,B$. The violation in~\eqref{eq:sh} is $r-w$ and the norm
is ten.

To see that $w\ge r$ allows exact extension, assign
\[
 h(DE)=1+r+w,\qquad h(ADE)=h(BDE)=3/2+w
\]
and set all five other missing ranks to $2$. Here is a short check.
Adjoining $E$ to a subset $S$ of $ABCD$ increases its rank by $r+w$
on $\varnothing,D$, by $w$ on $A,B,AB,AD,BD$, and by zero otherwise.
These increments are nonnegative and nonincreasing. The four ranks obtained by deleting one old label
from $V$ all equal $2$. For a pair $X,Y$ of old labels and
$S\subseteq ABCD\setminus XY$, the change from $I(X;Y\mid S)$ to
$I(X;Y\mid SE)$ is
$\Delta(SX)+\Delta(SY)-\Delta(S)-\Delta(SXY)$,
where $\Delta$ denotes the increment. All changes that can be nonzero are listed
below, up to exchange of $A,B$.
\[
\begin{array}{c|c|c|c}
 XY&S&I(X;Y\mid S)&\text{change}\\\hline
 AB&\varnothing&r&-r\\
 AB&D&0&w-r\\
 AC&\varnothing,\ D&a-1/2,\ 1/2&-r\\
 AC&BD&1/2&-w\\
 AD&B&1-a&w\\
 CD&AB&1/2&-w
\end{array}
\]
All resulting terms are nonnegative for $r\le w\le1/2$.
This checks the elementary submodularity and monotonicity conditions.

For the linear cone put $P_X=I(A;B\mid X)$. Then
\begin{equation}\label{eq:ing}
 P_C+P_D+I(C;D)-I(A;B)\ge0 .
\end{equation}
Indeed the intersection $Z$ of the first two subspaces has rank
$I(A;B)$. Modulo $X$, its image lies in the intersection of the images,
so $h(Z\mid X)\le P_X$. Submodularity gives
$h(Z)\le h(Z\mid C)+h(Z\mid D)+I(C;D)$. This proof works over every
field and~\eqref{eq:ing} survives sums and limits. The target violates it
by $r$, again with coefficient norm ten.

\subsection{Matching constructions}\label{sec:matching}
Let $U_T$ be the profile of a fair bit shared on $T$, with constants elsewhere.
Write $P$ for the profile of independent fair bits at $A,D$ with their
parity at $C$, and $Q$ for the same profile with that parity also at $E$.
All unused labels are constant. These profiles have rank equal to the
smaller of two and the number of groups met, the groups being $A,D,C$
for $P$ and $A,D,CE$ for $Q$. Write $O$ for the AND/OR profile with
constant $E$. In a weighted sum use
$\sym h=(h+h^{A\leftrightarrow B})/2$ for each row.

\begin{table}[ht]
\centering
\caption{Coefficients of symmetrized profiles. Here $x=r/10$, $y=r/12$.}
\label{tab:simple}
\begin{tabular}{@{}lccc@{}}
\toprule
Profile & $w=0$ & $w=1/2$ & $w=r/6$\\
\midrule
$U_{AC}$ & $1/2-6x$ & $1/2-8x$ & $1/3-10y$\\
$U_{AD}$ & $1/2-2x$ & $1/2-2x$ & $1/3$\\
$U_{ABD}$ & $2x$ & $2x$ & $0$\\
$U_{ACE}$ & $4x$ & $6x$ & $8y$\\
$U_{ABCE}$ & $4x$ & $3x$ & $4y$\\
$U_{ABDE}$ & $x$ & $2x$ & $0$\\
$U_{ABCDE}$ & $0$ & $0$ & $y$\\
$P$ & $1/2-2x$ & $0$ & $1/3-2y$\\
$Q$ & $0$ & $1/2-2x$ & $0$\\
$O$ & $0$ & $0$ & $1/3$\\
\bottomrule
\end{tabular}
\end{table}

All weights in Table~\ref{tab:simple} are nonnegative.
The first two columns give binary linear fits in the closed cone.
For direct verification, the following array gives fit minus target
divided by $x,x,y$, respectively, with one coordinate per symmetry class.
For instance the third fit has $A$-coordinate
$(1/3-10y+1/3+8y+1/3-2y)/2+4y+y+a/3=a-y$.
{\small
\[
\setlength{\arraycolsep}{2.15pt}
\begin{array}{c|rrrrrrrrrr}
 w&A&C&D&E&AB&AC&AD&AE&CD&CE\\\hline
 0&-1&0&-1&-1&1&1&1&1&-1&1\\
 1/2&-1&-1&0&-1&1&1&1&0&-1&1\\
 r/6&-1&1&-1&-1&1&0&1&1&-1&1
\end{array}
\quad
\begin{array}{c|rrrrrrr}
 w&ABC&ABD&ABE&ACD&ACE&ABCD&ABCE\\\hline
 0&-1&-1&1&-1&1&-1&-1\\
 1/2&-1&-1&-1&-1&1&-1&-1\\
 r/6&-1&-1&-1&-1&0&-1&-1
\end{array}
\]}
Interpolation between the first two columns proves $\lin(w)=x$.
Interpolating the first with the exact polymatroid extension at $r$
gives $\sh$ on $[0,r]$. Interpolating the first and third columns meets
the lower bound~\eqref{eq:sh} throughout $[0,r/6]$.

\paragraph{A second linear fit from the four-block construction.}
We spell out how Ercan's Theorem~5.1 and equation~(5.1)~\cite[p.~7]{Ercan}
yield the same benchmark here. Write $h^{(s)}_w$ for the target with
$r$ formally replaced by $s$ and $a=3/4+s/2$. On $ABCD$ the table
$2h^{(1/2)}_w$ is the four-block V\'amos rank: the singletons have rank
two, every pair except $CD$ has rank three, and all other nonempty sets
have rank four. The table $h^{(0)}_w$ is linear: use the first two
columns of Table~\ref{tab:simple} at $x=0$ and interpolate in $w$.

Let $R$ denote the unscaled rank of Ercan's product $Q_*$. Each factor
$e_k$ on a set $T$ contributes $\min(k,|S\cap T|)$ at $S$.
These uniform ranks are linear over a sufficiently large finite field
by the Vandermonde construction. At $w=1/2$, extend $R$ by taking $E$
to be a copy of $C$. At $w=0$, give $E$ the direct sum of the lines
in the following rank-one factors, with multiplicities indicated:
\[
   ABCD:1,\quad ABC:3,\quad AC:2,\quad BC:2,\quad ABD:1.
\]
Leave $E$ zero in every other summand. For $S$ in the order
$\varnothing,A,B,C,AB,AC,BC,ABC$, the increments on adjoining $E$ are
$(9,2,2,1,0,0,0,0)$ at zero and $(20,12,12,0,8,0,0,0)$ at one half.
Together with the fifteen four-block ranks these give, at both endpoints,
\[
 \max_{T\in\calM}\big|R_w(T)-20h^{(1/2)}_w(T)\big|=1,
\]
where $R_w$ denotes the extended rank. Interpolate the two extensions
with weights $1-2w,2w$. Since
$h_w=(1-2r)h^{(0)}_w+2r h^{(1/2)}_w$, the linear fit
$(1-2r)h^{(0)}_w+(r/10)R_w$ has error at most $r/10$.
Equation~\eqref{eq:ing} forces equality. This argument concerns the
linear comparison only.

\subsection{A finite product}
Let $G$ have $A=C\wedge D$, $B=C\vee D$, $E=C$, with probabilities
$(2,1,1,2)/6$ on $CD=00,01,10,11$. Each input below is a five-variable
experiment. Take the indicated number of independent repetitions of
\emph{each} experiment in a row, concatenating the observations per variable.
\[
\begin{array}{lr}
\toprule
 \text{Experiment}&\text{Repetitions}\\ \midrule
 U_{AC},U_{BC},U_{AD},U_{BD}&1887218755\\
 U_{ABD}&184637082\\
 U_{ABCE}&316202289\\
 Q,\ Q^{A\leftrightarrow B}&2111102503\\
 G&1779473736\\ \bottomrule
\end{array}
\]
With scale $10^{-10}$ this gives error below $0.00923186$ at $w=1/2$.
For example $H_G(CD)=\log_2 6-2/3$ and the scaled $CD$ rank is
\[
 10^{-10}\big(4\cdot1887218755+184637082+316202289
 +4\cdot2111102503+1779473736(\log_2 6-2/3)\big).
\]
Its shortfall from two is between $0.00923185424$ and $0.00923185425$.
The interval calculation in Section~\ref{sec:cert} checks all coordinates.
Since $0.00923186<x$, the chord to the first column of
Table~\ref{tab:simple} gives a strict improvement over the entire linear
cone for every $w>0$. Approximating the weights in this chord by rationals
preserves the strict inequality and yields a scaled finite product.

\section{The copy bound and its slack}\label{sec:copy}

For a finite law take a new variable $F$ by sampling the conditional
law of $E$ given $AB$, independently of $CDE$ given $AB$. Set
\[
 u=I(E;B\mid A),\quad v=I(E;A\mid B),\quad J=I(E;AB),\quad
 S=P_C+P_D+I(C;D)+2u+2v-J .
\]
All three of $u,v,J$ are unchanged if $E$ is replaced by $F$.
Since $J-u-v=I(A;B)-P_E$, the inequality $S\ge0$ is the
$n=2$ case of~\cite[Theorem~1]{MMRV} with conditioning variables $C,D$
and auxiliary variable $E$. We recall its proof to isolate the terms
used in Theorem~\ref{thm:finite}.

\begin{lemma}\label{lem:slack}
Put $L_X=I(F;X\mid A)+I(F;X\mid B)+I(A;B\mid FX)$. Then
\begin{equation}\label{eq:copy}
 S=I(C;D\mid F)+I(F;AB\mid CD)+L_C+L_D .
\end{equation}
Also
\begin{equation}\label{eq:gap}
 I(D;F)-I(C;D)-P_C
 \ \ge\ I(A;B)-P_E-P_D-P_C-I(C;D).
\end{equation}
\end{lemma}
\begin{proof}
Expanding $P_X-I(A;B\mid FX)$ by the chain rule and using
$I(F;X\mid AB)=0$ gives
$J-I(F;X)=P_X+u+v-L_X$ for $X=C,D$.
Sum the two identities and use
\[
 I(F;C)+I(F;D)=I(F;CD)+I(C;D)-I(C;D\mid F),
 \qquad J-I(F;CD)=I(F;AB\mid CD).
\]
This proves~\eqref{eq:copy}. The identity for $D$ alone with $L_D\ge0$
yields~\eqref{eq:gap}.
\end{proof}

On observed coordinates, writing $h_X=h(X)$, the linear form is
\begin{align*}
 S(h)={}&3h_{AB}+h_{AC}+h_{BC}+h_{AD}+h_{BD}+2h_{AE}+2h_{BE}\\
 &-2h_A-2h_B-h_E-h_{ABC}-h_{ABD}-3h_{ABE}-h_{CD}.
\end{align*}
It has norm 22 and value $-r$ at every $h_w$. The unconditional inequality
$S\ge0$ passes to $\calE$, giving $d(w)\ge r/22$.

We record what near equality forces for an individual law at $w=r$.
Put $q=\lambda H_{\bits}$, $\varepsilon=e_r(q)$ and $\delta=22\varepsilon-r$.
In the rest of this section, the information expressions on $q$ are in
scaled bits. Set
\[
 T=S+H(E\mid AC)+H(E\mid BC).
\]
The two added differences merely replace $h_{AC},h_{BC}$ by $h_{ACE},h_{BCE}$.
On the support of $u+v$ the coefficients of $T$ have the same signs
and at least $3/2$ times the magnitudes. Hence $T-\tfrac32(u+v)$
has norm $22-12=10$ and target value $-r$. It follows that
\begin{equation}\label{eq:margin}
 0\le u(q),v(q)\le4\varepsilon,\qquad
 \delta\ge T(q)+\tfrac32\big(8\varepsilon-u(q)-v(q)\big).
\end{equation}
For instance $I(F;E\mid A)\le I(F;C\mid A)+H(E\mid AC)$, so
\begin{equation}\label{eq:use}
 T\ge I(F;E\mid A)+I(F;E\mid B)+I(F;D\mid A),\qquad
 T\ge H(E\mid AC).
\end{equation}
The right side of~\eqref{eq:gap} has norm 14 and target value $r$,
so the left side on $q$ is at least $r-14\varepsilon$.

These observations already rule out exact equality for any finite law.
If $\delta=0$, then $u(q)=4\varepsilon>0$ and $I(F;E\mid A)=0$.
Conditional independence of the two draws over $AB$ gives
\[
 \V\big(\pr(E=i\mid AB)\mid A\big)
 =\pr(E=F=i\mid A)-\pr(E=i\mid A)^2=0
\]
for each $i$. Thus $E$ and $B$ are independent given $A$, contradicting
$u(q)>0$. Sections~\ref{sec:rank} and~\ref{sec:D} quantify this argument
without fixing $\lambda$.

\section{Coding operations and monotonicity}\label{sec:code}

We need a single map that works for many side-information tuples, including
ones whose conditional entropies equal the coding rate. The following
lemma also follows from Kupsa's encoding theorem~\cite[Theorem~3]{K}.
Apply it to independent blocks with one encoded coordinate, keeping
a second copy of $X$ and all side information unencoded. Subtracting
the unchanged side entropy from the convolution gives the minimum
below. The zero-entropy case is immediate.

\begin{lemma}\label{lem:bin}
For a finite joint law of $X$ and finitely many tuples $Y$, and any
$R\ge0$, there exist deterministic functions $Z_n$ of $X^n$ on independent
blocks, with at most $\lceil2^{nR}\rceil$ outputs, such that simultaneously
\[
 n^{-1}H(Z_n\mid Y^n)\longrightarrow\min\{R,H(X\mid Y)\}.
\]
The list may include the empty tuple.
\end{lemma}
\begin{proof}
Independently assign every input word to a uniform bin among
$M=\lceil2^{nR}\rceil$ labels. For a fixed pair $x^n,y^n$ of positive
probability, the expected mass conditional on $y^n$ of the bin of $x^n$
is at most $p(x^n\mid y^n)+1/M$. Jensen's inequality for $-\log_2$
therefore bounds the mean of $H(Z_n\mid Y^n)$ over assignments below by
\[
 \E\min\{-\log_2 p(X^n\mid Y^n),\log_2 M\}-1.
\]
Divided by $n$, this converges to the desired value by the law of large
numbers and bounded convergence for the truncated quantity. Every assignment
satisfies the upper bound $\min\{nH(X\mid Y),\log_2 M\}$. Choose one for
which the sum over the list of nonnegative shortfalls from these upper
bounds is at most its mean. That sum is $o(n)$.
\end{proof}

For a profile scaled by $\lambda$, use the rate $R/\lambda$ and scale
the block by $\lambda/n$. Adjoining a bin $Z$ of $X$ to a profile $h$
therefore gives
\begin{equation}\label{eq:principal}
 h(SZ)=\min\{h(S)+R,h(SX)\}.
\end{equation}
The profile including the bin belongs to the corresponding closed cone of
scaled entropy profiles. The formula is continuous even when an equality
among conditional entropies is lost in the finite approximations, so it
also applies to limits. Grouping labels and deleting labels preserve
membership. So does conditioning on $Z$, since a conditional profile
is a probability-weighted sum of the profiles of the laws given each
value of $Z$. For $0\le R\le h(X)$ this last operation gives
\begin{equation}\label{eq:condition}
 h'(S)=\min\{h(S),h(SX)-R\}.
\end{equation}
The argument applies anew to each successive profile. A diagonal choice of
finite approximations suffices for any finite composition.

\begin{proposition}
If $0\le w\le w'\le1/2$, then $d(w')\le d(w)$.
\end{proposition}
\begin{proof}
Append a bin of $C$ at rate $\Delta=w'-w$ to $E$. By~\eqref{eq:principal}
the observed coordinates containing $E$ become
$\min\{h(S)+\Delta,h(SC)\}$ and all other observed coordinates are
unchanged. Every required $SC$ is observed. This map is $1$-Lipschitz in
the observed sup norm. It sends $h_w$ to $h_{w'}$ since
$r+w'\le1$, $a+w'\le3/2$, and $3/2+w'\le2$.
Apply the map to any fit and its target.
\end{proof}

\section{Sharper fits by coding the input}\label{sec:cert}

We now use the same binning lemma to adjust two specific entries.
Simply appending more information to $E$ cannot lower an excessive
value of $H(C)$. Instead we retain $E$ inside $C$ and compress the
remaining information in $C$ with $DE$ as side information.

\subsection{From a source law to a coded profile}
Let $h$ be either source profile of Appendix~\ref{app:laws}. Both have
$h(E\mid C)=0$. Put
\[
 t_i=h(i\mid V\setminus i)\quad(i=A,B,D),\qquad
 c=h(CE\mid ABD),\qquad e=h(E\mid ABD).
\]
Define
\begin{equation}\label{eq:strip}
 q(S)=h(S)-\sum_{i\in S\cap ABD}t_i
 -c\ind_{\{C\in S\}}-e\ind_{\{E\in S,\ C\notin S\}} .
\end{equation}
To obtain $q$ in $\calE$, apply~\eqref{eq:condition} to $A,B,D$
in turn at rates $t_i$. Each step subtracts $t_i$ exactly from sets
containing $i$ by diminishing returns. The other rates are unaffected.
Condition next on a bin of $E$ at rate $e$. Sets containing $C$ or $E$
lose $e$, and all others, being subsets of $ABD$, stay fixed.
The remaining conditional entropy of $C$ given $ABDE$ is $c-e$.
Conditioning on its bin at this rate gives~\eqref{eq:strip}.

Append a bin of $A$ to $C$ at rate $R_1=q(A\mid CD)$, so that
\[
 g(S)=\min\{q(S)+R_1,q(SA)\}\quad(C\in S),
 \qquad g(S)=q(S)\quad(C\notin S).
\]
We still have $g(E\mid C)=0$. Finally replace $C$ by the pair consisting
of $E$ and a bin of the current $C$ at rate $R_2=g(C\mid DE)$.
For $C\in S$ the result is
\begin{equation}\label{eq:last}
 N(S)=\min\{g((S\setminus C)E)+R_2,g(SE)\},
\end{equation}
with all other entries unchanged. In~\eqref{eq:last}, $g(SE)=g(S)$
for these profiles. The formula with $g(SE)$ remains valid for the
approximating distributions without imposing this equality.

Both input tables give $R_2>g(C\mid AE),g(C\mid BE)$ and
$g(C\mid E)>R_2$, as verified below. Thus sets containing $A$ or $B$
keep their rank by diminishing returns. So do $CD,CDE$ by the choice
of $R_2$. Exactly $C$ and $CE$ decrease, each by $I_g(C;D\mid E)$.
This simultaneously reduces $I(C;D)$ and increases $P_C$ by the same
amount, preserving their sum in~\eqref{eq:copy}.

\subsection{The certificates}
Write $N_0,N_1$ for the outputs of this construction. For each column of
Table~\ref{tab:sharp} form the indicated nonnegative sum of symmetrized
profiles. Symmetrization takes place \emph{after} coding. The construction
shows membership in $\calE$.

\begin{table}[ht]
\centering
\caption{Numerators for the two coded fits with common denominator $10^{14}$.}
\label{tab:sharp}
\begin{tabular}{@{}lrr@{}}
\toprule
Profile & $w=r$ & $w=181/1250$\\\midrule
$U_{AC}$ &25824189470903&24746990051555\\
$U_{AD}$ &31055317475666&30380976446408\\
$U_{ABCE}$ &1442467773770&800321847145\\
$U_{ABCDE}$ &0&1185372222177\\
$P$ &25547928849892&22361660167754\\
$Q$ &55251494&2007444280\\
$O$ &1052475490146&1908109023513\\
$N_0$ &26208185599066&0\\
$N_1$ &0&26285499029817\\\bottomrule
\end{tabular}
\end{table}

For clarity we give the arithmetic algorithm. For each subset aggregate
the frequencies of all equal projections, obtaining positive counts $b_j$
of total $B_0$. Compute
\[
 H=\log_2 B_0-\frac1{B_0}\sum_j b_j\log_2 b_j .
\]
For every logarithm remove a power of two to reduce the argument to
$1\le x\le2$. Set $z=(x-1)/(x+1)$ and bound $\ln x$ by
\[
 0\le \ln x-2\sum_{i=0}^{31}\frac{z^{2i+1}}{2i+1}
 \le\frac{2z^{65}}{65(1-z^2)}.
\]
Divide the rational bounds by the opposite bounds for $\ln 2$.
In subsequent operations round interval endpoints outward to multiples
of $10^{-28}$, taking the minimum separately on each endpoint for
a minimum of two quantities. This also gives $11/90<r<1/8$.

Applying~\eqref{eq:strip}--\eqref{eq:last}, then Table~\ref{tab:sharp},
gives the following enclosures. Each error column is the maximum over
all 23 coordinates, with an entry furnishing its lower bound.
\[
\begin{array}{cclc}
\toprule
 w&I_g(C;D\mid E)&\text{Maximum error}&\text{Entry}\\\midrule
 r &(0.01152482,0.01152483)&(0.0069070514610,0.0069070514611)&AD\\
 w_1 &(0.01033987,0.01033988)&(0.0068851087483,0.0068851087484)&AC\\
\bottomrule
\end{array}
\]
Omitting the last operation at $r$ gives error greater than $0.00992744$
on $C$ alone. The supplementary program \texttt{verify.py} implements the
interval calculation, including the finite example in Section~\ref{sec:simple}.
The tables specify source laws, not laws realizing the coded profiles
in a single use. Convexity and monotonicity now complete the proof of
Theorem~\ref{thm:main}.

\section{Information in conditional copies}\label{sec:rank}

Throughout this section information is in \emph{nats}, without scaling.
Let $A,B,Z,Z'$ be finite random variables such that given $A,B$ the
last two are independent with the same conditional law. Set
\[
 x=I(Z;B\mid A),\quad y=I(Z;Z'\mid A),\quad
 k_a=\rank_{\mathbb R}P_{BZ\mid A=a}-1,\quad k=\sum_a p_a k_a,
\]
where $p_a=\pr(A=a)$ and only supported values are used. We call $k$
the mean excess rank. Put $\phi(t)=t\ln t-t+1$ for $t>0$ and $\phi(0)=1$.

\begin{theorem}\label{lem:gram}
If $k=0$, then $x=y=0$. Otherwise $m=e^x-1\le k$ and
\begin{equation}\label{eq:finitegram}
 y\ \ge\ G_k(x):=\frac{\phi(1+m)+k\phi(1-m/k)}{k+1}.
\end{equation}
In particular,
\begin{equation}\label{eq:gram}
 ky\ \ge\ \phi(e^x)\ \ge\ \cosh x-1\ \ge\ x^2/2 .
\end{equation}
\end{theorem}

When $k+1=n$ is an integer, $G_k(x)$ is a binary relative entropy:
the first argument is $e^x/n$ and the reference probability is $1/n$.
These are exactly the collision probabilities for two draws from a
uniform random subset of size $ne^{-x}$ and two independent uniform
draws from the whole set, when the subset size is integral.

\subsection{Proof of the bound}
In a cell $A=a$ suppress the conditioning and discard null rows and
columns. Write $p$ for the law of $B$, $q_i=\pr(Z=i)$, and set
\[
 Y_i=\frac{\pr(Z=i\mid B)}{q_i},\qquad X_i=Y_i-1,\qquad
 s_{ij}=\langle X_i,X_j\rangle_{L^2(p)},\qquad v_i=s_{ii}.
\]
The $Y_i$ are rescaled columns of the joint matrix after invertible
row scaling. Their span contains $1=\sum_i q_iY_i$, so the $X_i$ span
a space of dimension $k_a$. The likelihood ratio of the two draws at
$i,j$ relative to product mass is $1+s_{ij}$. Write $\E_i$ and
$\E_{ij}$ for averages first over the cell and then over one or two
\emph{independent} indices with law $q$ in that cell. Thus
\[
 \E_{ij}s_{ij}=0,\qquad y=\E_{ij}\phi(1+s_{ij}),\qquad
 x=\E_i D_i,\quad
 D_i=\E_p[Y_i\ln Y_i]\le\ln(1+v_i).
\]
The last step is Jensen's inequality under the posterior $pY_i$.

For clarity, the usual spectral estimate here is
$\sum_i q_i v_i\le k_a$ within each cell. Indeed, on the centered span,
the positive operator $\sum_i q_i X_i X_i^\top$ in orthonormal coordinates
is bounded by the identity: its quadratic form at $f$ is
$\E[\E(f(B)\mid Z)^2]\le\E[f(B)^2]$. Take traces. This is the
principal inertia description of the channel; see~\cite{PIC}.
Consequently $x\le\ln(1+\E_i v_i)\le\ln(1+k)$. At $k=0$ all $X_i$
vanish. Below suppose $k>0$ and put $c=m/k\in[0,1]$.

The key step is to translate every inner product by $c$ before using
the rank bound. For $0\le t<1$ consider
\[
 h_t(z)=\frac{e^z-1+c}{\sqrt{1+t(e^z-1)}}\qquad (z\ge0).
\]
This function is increasing and strictly convex. Indeed, writing
$d=1+t(e^z-1)$ and $\alpha=1-tc$, its first two derivatives are
\[
 \frac{e^z(d+\alpha)}{2d^{3/2}},\qquad
 \frac{e^z}{4d^{5/2}}\big[d(d-\alpha)+(1-t)(d+3\alpha)\big].
\]
Thus $\E_i[(v_i+c)/\sqrt{1+t v_i}]\ge h_t(x)$ by Jensen.

Within each cell take $U_i=(X_i,\sqrt c)$ and
$M_a=\sum_i q_i U_i U_i^\top/\sqrt{1+t v_i}$.
The inequality
$1+t s_{ij}\le\sqrt{(1+t v_i)(1+t v_j)}$
is Cauchy--Schwarz for $(1,\sqrt t X_i)$ and $(1,\sqrt t X_j)$.
Hence
\begin{align*}
 \E_{ij}\frac{(s_{ij}+c)^2}{1+t s_{ij}}
 &\ge \sum_a p_a\tr(M_a^2)
 \ge \sum_a p_a\frac{\tr(M_a)^2}{k_a+1}\\
 &\ge \frac{(\sum_a p_a\tr M_a)^2}{k+1}
 \ge \frac{(m+c)^2}{(k+1)(1+tm)} .
\end{align*}
Here the second step uses $\rank M_a\le k_a+1$ and the third is
weighted Cauchy--Schwarz. On the left, write
$s+c=(1-tc)s+c(1+ts)$ and use $\E_{ij}s_{ij}=0$. Subtracting $c^2$
and dividing by $(1-tc)^2$ gives
\begin{equation}\label{eq:resolvent}
 \E_{ij}\frac{s_{ij}^2}{1+t s_{ij}}
 \ \ge\ \frac{kc^2}{(1+tm)(1-tc)}
 =\frac1{k+1}\left(\frac{m^2}{1+tm}+\frac{kc^2}{1-tc}\right).
\end{equation}
Multiply by $1-t$ and integrate from zero to one. The identity
$\phi(1+s)=\int_0^1(1-t)s^2/(1+ts)\,dt$ follows by integrating
$\phi''(z)=1/z$ twice, and holds also at $s=-1$. This proves
\eqref{eq:finitegram}.

The middle expression in~\eqref{eq:resolvent} is at least
$m^2/(k(1+tm))$. Integration therefore gives $ky\ge\phi(e^x)$.
Finally $\phi(e^x)$ and $\cosh x-1$ agree at zero, and their derivatives
satisfy $xe^x\ge\sinh x$ since $1-e^{-2x}\le2x$.
The last inequality of~\eqref{eq:gram} follows from the series for
$\cosh$. This completes the proof of Theorem~\ref{lem:gram}.

We will also need the following intermediate estimate in a single cell.
Write $w_i=v_i/\sqrt{1+v_i}$. Then
\begin{equation}\label{eq:weighted}
 \left(\sum_i q_iw_i\right)^2\le 2k_a I(Z;Z'\mid A=a).
\end{equation}
Indeed, the integral formula gives
$2\phi(1+s)\ge s^2/(1+\max\{s,0\})$ for $s\ge-1$.
Since $1+\max\{s_{ij},0\}\le\sqrt{(1+v_i)(1+v_j)}$, the same trace
estimate, now for $\sum_i q_iX_iX_i^\top/\sqrt{1+v_i}$ on the
$k_a$-dimensional centered span, proves~\eqref{eq:weighted}.
At $k_a=0$ both sides vanish.

\subsection{Equality and sharpness}

Two outputs in a cell may be merged if they have the same posterior
law of $B$, equivalently the same $Y_i$. The inverse operation splits a
label by private randomness independent of $B$, separately for each draw.
Neither operation changes the rank or either information.

\begin{proposition}\label{prop:design}
Suppose $x>0$. Equality in~\eqref{eq:finitegram} holds exactly as follows.
The numbers $n=k+1$ and $\ell=ne^{-x}$ are integers. In each cell, after
merging, there are $n$ labels. Each input $B$ specifies an $\ell$-subset
of these labels, from which the channel draws uniformly. The random subset
contains each label with probability $\ell/n$ and each distinct pair with
probability $\ell(\ell-1)/(n(n-1))$.
\end{proposition}
\begin{proof}
Equality of the integrals forces equality throughout the Gram estimate
at any $0<t<1$, by continuity and nonnegativity of the differences.
Strict convexity and monotonicity of $h_t$ force
$D_i=x=\ln(1+v_i)$ for every supported label in every cell.
Consequently $v_i=m$ and equality in the posterior Jensen step forces
$Y_i$ to be $1+m$ wherever it is positive. For distinct merged labels
the denominator Cauchy--Schwarz inequality is strict: the vectors have
first coordinate one and are different. Hence $s_{ij}=-c$ for every
such pair. Taking the inner product of $X_i$ with $\sum_j q_jX_j=0$
now gives $q_i m-(1-q_i)c=0$, so each merged label has mass $1/(k+1)$.
This proves integrality of $n$. Every row has equal nonzero entries
$(1+m)/n$, proving integrality of $\ell$. The claimed inclusion
probabilities follow from $\E_pY_i=1$ and $\E_p Y_iY_j=1-c$.

Conversely these inclusion probabilities give diagonal $m$ and
off-diagonal $-c$ in the centered Gram matrix. Its rank is $n-1$,
with kernel spanned by the all-ones vector. Uniform rows on the chosen
subsets give $x=\ln(n/\ell)$, and averaging $\phi(1+s_{ij})$ gives
exactly~\eqref{eq:finitegram}.
\end{proof}

Thus weighted designs, including the uniform law on all $\ell$-subsets,
attain the bound. For other information values we do not assert that
$G_k$ is the infimum at fixed $k$. We can nevertheless determine two
sharp constants.

\begin{proposition}\label{prop:sharp}
For each fixed $x>0$ the infimum of $ky$ over finite conditional
channels with this $x$ and unrestricted positive $k$ is $\phi(e^x)$.
For every fixed integer $k\ge1$, the infimum of $ky/x^2$ over channels
of excess rank $k$ with $x>0$ is $1/2$, even with $A$ constant.
\end{proposition}
\begin{proof}
For fixed $x>0$ take $n$ large, and in two cells use the uniform designs
with subset sizes $\lfloor ne^{-x}\rfloor$ and $\lceil ne^{-x}\rceil$.
Their information values bracket $x$; choose cell probabilities to
obtain $x$ exactly, using just one cell if the sizes agree.
Both cells have $k=n-1$. Their information values converge to $x$,
and $kG_k(z)\to\phi(e^z)$ uniformly on bounded $z\ge0$ since
$\phi(1-u)=O(u^2)$ near zero. This proves sharpness
by~\eqref{eq:gram}.

For fixed $k$ use labels $0,\ldots,k$ and $0<\tau<1/k$. Give each
positive input probability $\tau$, and for each positive output set
\[
 \pr(Z=i\mid B=b)=\tau\,\ind_{\{i\ne b\}},
\]
assigning all remaining mass to zero in both laws. Subtracting row
zero from row $i>0$ gives $\tau(e_0-e_i)$; these differences span
the zero-sum subspace, so the joint matrix has rank $k+1$.
For $i>0$, $q_i=\tau(1-\tau)$ and $D_i=-\ln(1-\tau)$.
Since $\pr(Z=0\mid B)=1-k\tau+\tau\ind_{\{B>0\}}$, we have
$v_0=k\tau^3(1-k\tau)/q_0^2$ and hence $D_0=O_k(\tau^3)$.
It follows that $x=k\tau^2+O_k(\tau^3)$.

For positive indices the diagonal $s_{ii}$ is $\tau/(1-\tau)$ and
the off-diagonal $s_{ij}$ is $-\tau^2/(1-\tau)^2$.
Also $s_{i0}=O_k(\tau^2)$ by Cauchy--Schwarz, and $s_{00}=v_0$.
In $\sum_{ij}q_iq_j\phi(1+s_{ij})$, the positive diagonal therefore
contributes $k\tau^4/2+O_k(\tau^5)$ by Taylor's formula. All other terms
together contribute $O_k(\tau^5)$. Hence $ky/x^2\to1/2$, as required.
\end{proof}

\subsection{A quantitative condition for equality in MMRV}
Recall $u=I(E;B\mid A)$, $v=I(E;A\mid B)$ and the slack $S$ of
Section~\ref{sec:copy}, now all in nats. Write $\bar k_A$ for the mean
excess rank of the conditional matrices of $(B,E)$ given $A$, and
$\bar k_B$ for the analogous quantity with $A,B$ exchanged.
Set $G_0(0)=0$ and read $0/0$ as zero.

\begin{proposition}\label{prop:mmrv}
For any finite law of $A,B,C,D,E$,
\begin{align*}
 S+H(E\mid AC)+H(E\mid BC)
 &\ge G_{\bar k_A}(u)+G_{\bar k_B}(v)\\
 &\ge \frac{\cosh u-1}{\bar k_A}+\frac{\cosh v-1}{\bar k_B}.
\end{align*}
If $E$ is determined by each of $AC$ and $BC$, in particular if it is
a function of $C$, then $S=0$ implies $u=v=0$.
\end{proposition}
\begin{proof}
Take the conditional copy $F$ of $E$ over $AB$ from
Section~\ref{sec:copy}. The chain rule gives
$I(F;E\mid A)\le I(F;C\mid A)+H(E\mid AC)$ and similarly for $B$.
Thus~\eqref{eq:copy} bounds the sum of the two copy informations by
the left side. Apply Theorem~\ref{lem:gram} to each and use the
comparison of its two bounds. Zero ranks force zero input information.
\end{proof}

This statement concerns specified auxiliaries. Csirmaz and
Csirmaz~\cite[(14)]{CCpair} ask about equality after optimizing the
auxiliaries for a fixed pair, without our functional assumptions.
Matveev and Romashchenko~\cite[Section~1.1]{MR} study the extension
profile of a fixed pair with one auxiliary. Here the pair itself may
vary when fitting the tables. The nonlinear estimates above apply
before any scaling or passage to a closed cone.

\subsection{Reducing to a pair of draws}
We return to Theorem~\ref{thm:finite}. Throughout the rest of this
section and the next, unscaled entropies and divergences are in nats.
Write
\[
 b=\frac{\ln 2}{\lambda},\qquad q=H/b,\qquad
 K=2^{-22},\qquad \delta=22\varepsilon-r.
\]
Thus an estimate on $q$ in scaled bits becomes an estimate on $H$ after
multiplication by $b$. All singleton targets exceed $r/10$, so each
$m_X$ is at least two. We continue to use the conditional copy $F$.
For the small-entropy estimates below we retain a uniform cell bound.
Define
\[
 k_A=\max\left\{1,\ \max_{a_0}
 \rank_{\mathbb R}\big[\pr(B=j,E=i\mid A=a_0)\big]_{j,i}-1\right\},
\]
over supported $a_0$, and define $k_B$ by exchanging $A,B$.
We prove $\delta\ge K/k$ for each $k=k_A,k_B,m_C$. This implies the
first term of~\eqref{eq:finite} since $k_A\le\min(m_B,m_E)-1$
and $k_B\le\min(m_A,m_E)-1$.

Suppose $\delta<K/k$. The $k_B$ case follows by exchange, so it suffices
to treat $k_A$ and $m_C$. In the former case take $Z=E,Z'=F$.
For $k=m_C$, at each $a_0$ retain one modal label of $E$ for each
supported $(a_0,c_0)$. Encode the distinct retained labels by separate
indices, and send all others to a single residual index. Use the same
index set of size $k+1$ at every $a_0$, allowing the map to depend on
$a_0$. Apply it to $E,F$ to give $Z,Z'$. The centered dimension for
Theorem~\ref{lem:gram} is then at most $k$ in either case.

In the recoded case the residual probability is at most $H(E\mid AC)$
since $1-p_{\max}\le-\ln p_{\max}\le H$ for each conditional law.
On the residual event adjoin $C$ at cost at most $\ln k$.
Elsewhere $A,Z$ determine $E$. Hence
\[
 H(E\mid AZ)\le H(E\mid AC,Z)+\pr(\text{residual})\ln k
 \le (1+\ln k)\delta b
\]
by~\eqref{eq:margin}--\eqref{eq:use}.
In both cases we have
\begin{align}
 H(A),H(B)&\le7b/8,\qquad H(Z\mid A)\le21b/80,\notag\\
 I_0=I(Z;B\mid A)&\ge b/46,\qquad J_0=I(Z;Z'\mid A)<Kb/k .
 \label{eq:draw}
\end{align}
Indeed $r<1/8$ and the singleton bounds give the entropy estimates, using
$H(Z\mid A)\le H(E)$. By~\eqref{eq:margin}, $u(q)\ge4\varepsilon-2\delta/3$.
Since $\varepsilon\ge r/22>1/180$ and $1+\ln k\le2k$, the loss from
recoding still leaves
$I_0/b\ge4/180-(2/3+2)K>1/46$. The bound on $J_0$ follows by data
processing and~\eqref{eq:use}.

\subsection{Small unscaled entropies}
For $b\ge2^{-9}$, Theorem~\ref{lem:gram} gives
$J_0\ge b^2/(2\cdot46^2 k)>Kb/k$, a contradiction.
When $b$ is smaller the quadratic estimate alone loses a factor of $b$.
We now use it to isolate the contribution from rare events.

Put $L=\ln(1/b)>9\ln2>6$ and $s=b/L$. For a variable of entropy
at most $\gamma b$, $0<\gamma\le1$, the probability $p$ of being
outside a chosen mode satisfies $p\le\gamma s$. Indeed $p\le H\le b$
and $pL\le p\ln(1/p)\le H$. Choose a mode $a_0$ of $A$ with mass
$\alpha\ge1-s>7/8$. The contribution to $I_0$ from the other values
of $A$ is at most $\sqrt{2ksJ_0}<b/2048$ by Theorem~\ref{lem:gram}
and Cauchy--Schwarz. Therefore
\[
 i_0=I(Z;B\mid A=a_0)>b/48,\qquad
 j_0=I(Z;Z'\mid A=a_0)<Kb/(k\alpha).
\]
In the rest of this section condition on $A=a_0$. Denote the nonmodal
events for $B,Z,Z'$ by $R_B,R_Z,R_{Z'}$, taking the same mode for the
two draws. Write $p=\pr(R_B)$, $q_*=\pr(R_Z)$, $\omega=\pr(R_B R_Z)$.
Dividing the entropy estimates in~\eqref{eq:draw} by $\alpha$ gives
$p\le s$ and $q_*\le3s/10$.

Use the notation of Theorem~\ref{lem:gram} for this conditional law,
writing $y_i=Y_i$ and $w_i=v_i/\sqrt{1+v_i}$ as in~\eqref{eq:weighted}.
With $\tau=b^{-2}$ set $\rho=\tau\ln\tau/(\tau-1)^2$.
The contribution to $D_i$ from $y_i>\tau$ is at most $\rho v_i$ since
$y\ln y/(y-1)^2$ decreases for $y>1$.
Consequently $D_i$ is at most its contribution from $1<y_i\le\tau$
plus $\min\{D_i,\rho v_i\}$. In fact
\[
 \min\{D_i,\rho v_i\}\le\sqrt b\,w_i .
\]
For $v_i\le\tau$ use $\rho\sqrt{1+\tau}\le3Lb$.
For $v_i>\tau$ use
$\ln(1+v_i)/w_i\le\ln(1+\tau)\sqrt{1+\tau}/\tau\le3Lb$
by monotonicity of $t/(2\sinh(t/2))$. Both numerical bounds follow
from $\tau=b^{-2}>2^{18}$, and $3L\sqrt b<1$ since $Le^{-L/2}$
decreases for $L>2$. By~\eqref{eq:weighted} the averaged remainder is at most
$\sqrt{2bkj_0}<b/1024$.

On the remaining positive cells, $R_B R_Z$ contributes at most $2L\omega$.
Cells with exactly one modal label contribute at most
$q_*[-\ln(1-p)]+p[-\ln(1-q_*)]\le4s^2$ since their likelihood ratios
are bounded by the reciprocal mass of the modal label. At the double
mode the joint mass exceeds its product counterpart by $\omega-pq_*$,
so its positive contribution is at most
$\omega/((1-p)(1-q_*))\le2\omega$. We conclude
\[
 b/48<i_0\le b/1024+(2L+2)\omega+4s^2,\qquad \omega>s/128.
\]
Conditional independent sampling and Cauchy--Schwarz now imply
$z=\pr(R_ZR_{Z'})\ge\omega^2/p>s/2^{14}$. Thus
\[
 x=\frac{z}{q_*^2}>\frac{100}{9\cdot2^{14}s}>e^{L/9}>2,
\]
where the penultimate comparison uses $L>6$ and $e^{8L/9}>2^8$.
Passing to the two nonmodal indicators and keeping only the joint
success term in the $\phi$ representation of divergence gives
\[
 j_0\ge q_*^2\phi(x)\ge\tfrac12 q_*^2(x-1)\ln x
 >zL/36>b/(36\cdot2^{14}).
\]
Here $\ln x\ge2(x-1)/(x+1)$ for $x\ge1$.
This contradicts $\alpha j_0\le J_0<Kb/k$ and proves the first
support bound.

\section{A bound for the remaining support}\label{sec:D}

Write $m=m_D$, $M=4096m$ and suppose $\delta<M^{-1024}$. We retain
the notation $b=(\ln2)/\lambda$ and use the original copy $F$.
By~\eqref{eq:gap} and the norm computation following~\eqref{eq:use},
\begin{equation}\label{eq:contr}
 G_*:=I(D;F)-I(C;D)-P_C\ge(r-14\varepsilon)b>b/25
\end{equation}
since $\varepsilon=(r+\delta)/22$ and $r>11/90$.
Also $H(D)\ge b/2$, so $b\le2\ln m\le M$. All singleton entropies
including $H(F)$ are at most $2b$. We contradict~\eqref{eq:contr}
in two ranges of $b$.

\subsection{Approximating a prediction \texorpdfstring{when $b\ge M^{-112}$}{at moderate entropy}}
Put $\eta=b/M<1/2$. For each label $j$ of $D$ set
\[
 L_j(f)=-\ln\big((1-\eta)\pr(D=j\mid F=f)+\eta/m\big),
 \qquad L=\ln(m/\eta)\le114\ln M\le M .
\]
All losses lie in $[0,L]$. Write $a_j,b_j,z_j$ for the conditional
expectations of $L_j(F)$ given $A,B,AB$, respectively.
Conditional independent sampling gives
\[
 \E(z_j-a_j)^2=\E\big[\operatorname{Cov}(L_j(E),L_j(F)\mid A)\big]
 \le L^2\sqrt{\delta b/2}.
\]
Indeed the product of the two losses is bounded between zero and $L^2$.
Compare its mean under the true law to that under conditional independence
given $A$, using Pinsker's inequality and $I(E;F\mid A)\le\delta b$.
The same holds for $B$, so $\E|a_j-b_j|\le2L(\delta b/2)^{1/4}$.

Round the vectors $(a_j)$ and $(b_j)$ down to a grid of width $\eta$
with the same offset in each corresponding pair. A uniform offset
separates two numbers with probability at most their distance divided
by $\eta$. By a union bound and averaging there are deterministic
roundings $U=U(A)$ and $W=W(B)$ with
\[
 p=\pr(U\ne W)\le2mL(\delta b/2)^{1/4}/\eta\le M^{-139}.
\]
Here $1/\eta\le M^{113}$ and $(\delta b/2)^{1/4}<M^{-255}$.
There are at most $(2+L/\eta)^m$ labels, whose logarithm is at most $M^2$.
Fano's inequality therefore gives
$H(U\mid W)\le p(1-\ln p)+pM^2\le2M^{-137}$.

Given $U$, average the smoothed probability vectors defining the losses
over $F$ conditional on $U$. The cross entropy against that predictor
bounds the conditional entropy above, and Jensen gives
\begin{align*}
 H(D\mid U)
 &\le \E\sum_j \pr(D=j\mid U)\E[L_j(F)\mid U]\\
 &\le \E\sum_j \pr(D=j\mid A)a_j+\eta.
\end{align*}
For the last step each $a_j$ varies by at most $\eta$ within a cell of $U$.
The sum on the right averages the loss under the product of the conditional
laws of $D$ and $F$ given $A$. Replacing that product by the true law
costs at most $L\sqrt{\delta b/2}$ by~\eqref{eq:use} and Pinsker.
The true loss is at most $H(D\mid F)-\ln(1-\eta)\le H(D\mid F)+2\eta$.
Consequently
\[
 I(D;F)\le I(D;U)+3\eta+L\sqrt{\delta b/2}.
\]
But $I(D;U)\le I(C;D)+H(U\mid C)$ and
$H(U\mid C)\le I(U;W\mid C)+H(U\mid W)\le P_C+H(U\mid W)$.
This yields $G_*/b\le2M^{-25}+3/M+M^{-398}<1/2000$.

\subsection{Rare events \texorpdfstring{when $b<M^{-112}$}{at low entropy}}
Now let $L=\ln(1/b)>112\ln M>900$, $s=b/L$. As before write $R_X$
for the event outside a fixed mode of $X$, with the same mode for $E,F$.
Its probability $p_X$ is at most $2s$. Indeed $p_X\le H(X)\le2b$,
$p_X\ln(1/p_X)\le2b$ and $2s\ln(1/(2s))\ge2b$.
Set $z=\pr(R_D R_F)$. Splitting off the mode of $D$ gives
\[
 H(D)\le p_D(L+\ln L+1+\ln m)+s/e
\]
by $p_D\ln(s/p_D)\le s/e$, with $e$ Euler's number.
At the modal value of $F$ the nonmodal probability of $D$ is at most
$2s/(1-2s)<b$. Thus $H(D\mid F)\ge(p_D-z)L$, so
\begin{equation}\label{eq:rare}
 I(D;F)\le zL+2s(1+\ln L+\ln m)+s/e .
\end{equation}

For an event of mass $u$ under $P$ and $v$ under $Q$ we use
$D(P\Vert Q)\ge tu-(e^t-1)v$ for $t\ge0$.
This follows by tilting $Q$ by the exponential of $t$ times the
indicator and using $\ln(1+x)\le x$ on the normalizing constant.
Apply this at $t=L$ to $R_C R_D$ relative to the product of the marginals,
and to $R_C^cR_AR_B$ relative to conditional independence of $A,B$
given $C$. The reference masses are at most $4s^2$ and $4s^2/(1-2s)$.
The two actual masses sum to at least $\pr(R_A R_B R_D)$, giving
\begin{equation}\label{eq:prod}
 I(C;D)+P_C\ge L\pr(R_A R_B R_D)-12s^2/b.
\end{equation}

Use the same test at $t=L/2$ for $R_A^c R_E R_F$ relative to conditional
independence given $A$. The reference mass is at most $4s^2/(1-2s)$.
Since the divergence is at most $\delta b$, the actual mass is at most
$2\delta s+16s^2/(L\sqrt b)$. With $Y=\pr(R_F\mid AB)$, conditional
independent sampling gives $\E[\ind_{R_A^c}Y^2]=\pr(R_A^cR_ER_F)$.
Hence
\[
 \pr(R_A^cR_BR_F)\le
 \sqrt{\pr(R_B)\pr(R_A^cR_ER_F)}
 \le s\sqrt{4\delta+32\sqrt b/L^2}.
\]
Exchange $A,B$ for the other mixed case. On the modal $AB$ pair the
conditional law of $DF$ is a product, so that pair contributes at most
$4s^2/(1-4s)\le8s^2$ to $z$. On $R_A R_B$ the contribution is at most
$\pr(R_A R_B R_D)$. Combining~\eqref{eq:rare} and~\eqref{eq:prod} yields
\[
 \frac{G_*}{b}\le
 2\sqrt{4\delta+32\sqrt b/L^2}+8s+
 \frac{2(1+\ln L+\ln m)+1/e}{L}+\frac{12}{L^2}
 <\frac{37}{1000}.
\]
For the last comparison use $\ln L/L<7/900$, $\ln m/L<1/112$,
$1/e<1$ and $s,\sqrt b,\delta<2^{-100}$. This again contradicts
\eqref{eq:contr} and completes the proof of Theorem~\ref{thm:finite}.

\section{Open questions}

The linear distance is constant, while the almost-entropic distance
initially decreases at the same rate as the Shannon distance. How far
does this equality persist? The two lower bounds meet at $w=6r/11$,
so the interval of equality starts at zero and ends somewhere in
$[r/6,6r/11]$. Convexity ensures it is an interval.
At $w=r$ the remaining question is whether the copy bound is sharp in
the closure. Theorem~\ref{thm:finite} rules out any proof of sharpness
by scaled laws with even one uniformly bounded alphabet. A uniform
improvement of the lower bound would require a further obstruction that
survives simultaneous growth of all five alphabets.

\section*{Data and verification}\label{sec:verification}
The appendix specifies both integer frequency tables. The accompanying
files \texttt{exact.py} and \texttt{verify.py} check the algebraic
identities, certificate values and selected numerical estimates used in
the proofs. The script \texttt{channels.py} checks finite instances of
the design identities and the leading coefficients for the sparse
channels. The accompanying Lean proofs cover selected statements,
including $ky\ge\cosh x-1$ for finite channels with conditioning.
The integral argument for
\eqref{eq:finitegram}, its equality classification and the passage from
arbitrary finite laws to the support estimates are mathematical proofs;
the formalization is not a verification of the entire article.

\section*{Use of AI tools}
AI tools assisted with literature searches, proof search, mathematical
derivations, implementation, formalization and drafting. The author
directed the work and is responsible for the mathematical claims.
The preceding statement specifies the scope of the formal proofs and
computational checks.

\appendix
\clearpage
\section{Source frequencies}\label{app:laws}
\renewcommand{\arraystretch}{0.91}

Each five-digit word specifies one outcome in $ABCDE$ order. Divide the
integer following it by the indicated total to obtain its probability.
All unlisted outcomes have zero probability. The corresponding files
are \texttt{N0.json} and \texttt{N1.json}. The profiles $N_0,N_1$ used
in Table~\ref{tab:sharp} result from applying the operations in
Section~\ref{sec:cert} to these sources.

\smallskip
\noindent\textbf{Source for $N_0$.} The 86 counts sum to $100000000000$.
Support sizes are $(3,4,9,4,2)$.
\begin{center}
\footnotesize\ttfamily
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}*{4}{lr}@{}}
\toprule
00001 & 20429414560 & 02510 & 1 & 11710 & 2366272 & 20700 & 22428 \\
00021 & 19157547 & 02530 & 9448 & 11811 & 16147035 & 20720 & 244793 \\
00120 & 1354874221 & 02611 & 40872602 & 12031 & 54319220 & 21001 & 1525259341 \\
00311 & 3086403969 & 02811 & 50686 & 12130 & 6007499123 & 21021 & 3014 \\
00400 & 421572310 & 03031 & 1 & 12200 & 695086 & 21220 & 27176465 \\
00410 & 237 & 03130 & 16353528 & 12210 & 2871980872 & 21311 & 164307269 \\
00500 & 14230 & 03200 & 2265983 & 12530 & 21667074 & 21331 & 4549343 \\
00621 & 32865047 & 03331 & 158513 & 12631 & 132613098 & 21400 & 40428202 \\
00821 & 1476469 & 03831 & 746429 & 12730 & 735452 & 21410 & 59 \\
01011 & 16204143122 & 10011 & 854763001 & 12811 & 196949 & 21500 & 42544418 \\
01100 & 10454234683 & 10100 & 499541899 & 13031 & 1 & 21700 & 1432153 \\
01220 & 16627702 & 10410 & 21475002 & 13130 & 93476928 & 22011 & 2516503 \\
01331 & 235501230 & 10500 & 2634080 & 13200 & 343058 & 22200 & 209085 \\
01410 & 327021853 & 10601 & 9963073 & 13230 & 1154214061 & 22220 & 1609897 \\
01500 & 108404 & 10700 & 96363 & 13631 & 1 & 22331 & 990840 \\
01601 & 217926218 & 10801 & 518672 & 13831 & 6108557 & 22510 & 482041 \\
01801 & 10362589 & 11031 & 3193124386 & 20021 & 3901502397 & 22710 & 16511 \\
02031 & 133274530 & 11110 & 16355824456 & 20301 & 6053936740 & 23200 & 108917 \\
02110 & 1109861088 & 11200 & 1051470409 & 20311 & 39535400 & 23230 & 4542 \\
02200 & 4681906 & 11430 & 79586542 & 20321 & 1185710716 & 23331 & 41182 \\
02220 & 2401579 & 11510 & 69933670 & 20420 & 82168255 \\
02331 & 6400175 & 11611 & 287920990 & 20520 & 7203299 \\
\bottomrule
\end{tabular*}
\end{center}

\noindent\textbf{Source for $N_1$.} The 71 counts sum to $100000000002$.
Support sizes are $(4,4,6,4,2)$.
\begin{center}
\footnotesize\ttfamily
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}*{4}{lr}@{}}
\toprule
00001 & 17379536028 & 03331 & 672764 & 13200 & 4427874 & 30311 & 4964270 \\
00120 & 2568025735 & 03430 & 3587370 & 13230 & 1308153649 & 30321 & 1320887715 \\
00311 & 2054084986 & 03531 & 1001534 & 13430 & 937169 & 30420 & 4937245 \\
00400 & 185184323 & 10011 & 828170604 & 13531 & 5616364 & 30521 & 1605581 \\
00521 & 7298647 & 10100 & 811363698 & 20021 & 5220959780 & 31220 & 624062 \\
01011 & 13764089491 & 10410 & 8600956 & 20120 & 70171742 & 31311 & 24746811 \\
01100 & 13612986217 & 10501 & 3226928 & 20301 & 4268730532 & 31331 & 214 \\
01220 & 172805943 & 11031 & 2619064053 & 20311 & 19961245 & 31420 & 961376 \\
01331 & 186413056 & 11110 & 17325713143 & 20420 & 87875684 & 31521 & 22976917 \\
01410 & 143422830 & 11200 & 1981657961 & 21001 & 1680748887 & 32210 & 58424 \\
01501 & 145408090 & 11430 & 25783768 & 21120 & 175371572 & 32511 & 371877 \\
02031 & 184803005 & 11511 & 207361326 & 21311 & 98393522 & 32531 & 13 \\
02110 & 1648890341 & 12031 & 74575702 & 21400 & 37554953 & 33220 & 82 \\
02200 & 90042869 & 12130 & 5190235504 & 22011 & 4474402 & 33331 & 65 \\
02511 & 28906381 & 12200 & 17880929 & 22100 & 4319038 & 33430 & 12 \\
03130 & 24251937 & 12210 & 4147025005 & 23301 & 51076 & 33521 & 45 \\
03200 & 22703709 & 12531 & 86996176 & 23400 & 140052 & 23100 & 94599 \\
03220 & 352 & 13130 & 78111778 & 23420 & 14 \\
\bottomrule
\end{tabular*}
\end{center}
\end{document}